\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\ii}{\mathrm i}

\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the seventy-fifth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\Q}{\mathbb Q}
\newcommand{\La}{\mathcal L}
\newcommand{\Ac}{\mathcal A}
\newcommand{\T}{\mathbb T}
\newcommand{\Rn}{\mathbb R_{\mathrm{an}}}
\newcommand{\Rne}{\mathbb R_{\mathrm{an},\exp}}

\newcommand{\ord}{\operatorname{ord}}

\allowdisplaybreaks[1]
\hypersetup{pdftitle={CGI 75 — Integer Zeros of Polynomial Phase Sums and Sharp Degree Bounds for Recovering Algebraic Functions}}
\title[CGI 75 --- Integer zeros and algebraic functions]{CGI 75 --- Integer Zeros of Polynomial Phase Sums\\
and Sharp Degree Bounds for Recovering\\ Algebraic Functions}
\begin{document}
\begin{abstract}
A sum of \(m\) distinct polynomial phases of degree at most \(k\),
with nonzero real-analytic amplitudes from a family definable
in a fixed o-minimal expansion of the real field, has \(O(H^{1-\delta})\) zeros in every interval of
\(H\) consecutive integers. Each phase difference
must have an irrational nonconstant coefficient. The bound is uniform
when the phases share a fixed clearing modulus for their rational
parts. The exponent depends
only on \(k,m\), and one may take \(\delta=1/m\) for linear
phases. Two terms already allow infinitely many zeros.
For rational functions and exponentials of rational functions,
we exhibit a purely transcendental residue field for evaluation
on each of finitely many progressions. Outside a set satisfying a similar power
bound, a polynomial with such coefficients that vanishes on one
branch of a fixed irreducible algebraic function vanishes on all
its branches. This remains true for algebraic tests with auxiliary
variables. For a fractional power with reduced denominator \(b>1\),
equations of degree below \(b\) can approximate its modulus
within fixed factors only on a set of upper Banach density zero.
On long intervals the density can decay arbitrarily slowly.
\end{abstract}
\maketitle

\section{Zeros at consecutive integer arguments}
\label{sec:intro}
Write \(e(z)=\exp(2\pi\ii z)\). On the five million consecutive
integers \(100\,000\,001\le n\le105\,000\,000\), consider the root
of the linear equation \(W-w(n)=0\), where
\[
 w(n)=\frac{n\big(e(\xi n)-1\big)}{2\pi\ii},
 \qquad \xi=\frac{1}{100}+10^{-12}.
\]
Exactly \(50\,000\) integers pass the test
\(0.9\sqrt n\le |w(n)|\le1.1\sqrt n\).
None satisfies \(w(n)^2=n\).

To see both counts, put \(X=10^8\) and \(\epsilon=10^{-12}\).
For \(100\mid n\), the term \(n/100\) contributes an integer number of turns. With \(t=\pi\epsilon n\) we have
\[
 \frac{|w(n)|}{\sqrt n}
   =\left(\frac nX\right)^{3/2}\frac{\sin t}{t}.
\]
Here \(n\ge X+100\) and \(0<t<0.00042\). The ratio lies strictly
between \(1\) and \(1.076\), since
\[
 (1+10^{-6})^{3/2}(1-0.00042^2/6)>1,\qquad
 1-t^2/6\le\sin(t)/t\le1,\qquad 1.05^{3/2}<1.076.
\]
If \(100\nmid n\), then
\(\mathrm{dist}(\xi n,\Z)\ge 1/100-\epsilon n\).
The inequality \(|\sin(\pi y)|\ge2\,\mathrm{dist}(y,\Z)\)
gives \(|w(n)|/\sqrt n>1.1\).
Thus the approximate hits are precisely the multiples of \(100\),
and none of them is exact.

This finite example uses a rational frequency.
Proposition~\ref{prop:slow} gives a fixed irrational frequency with
arbitrarily slow decay of the proportion of approximate hits.

To count exact hits we study the integer zeros of sums of the form
\begin{equation}\label{eq:signal}
 \sum_{j=1}^m a_j(n)e(P_j(n))=0,\qquad n\in\Z.
\end{equation}
For constant amplitudes and linear phases this is a zero
problem for a simple linear recurrence. Allowing even one
amplitude to be analytic in \(1/n\) changes the answer.
For every \(k\ge1\) there exist an irrational \(\alpha\) and a
real entire function \(f\) with \(f(0)=0\), \(f'(0)=1\), such that
\[
                e(\alpha n^k)=e(f(1/n))
\]
for infinitely many positive integers \(n\).
We prove a uniform bound on how many such coincidences can occur
in any interval, even when the amplitudes have very different
growth at infinity.

\subsection{The interval bound}
Fix an o-minimal expansion of the real ordered field. Thus
each definable subset of the line is a finite union of points
and intervals. Parameters are allowed. A complex-valued function
is definable if its real and imaginary parts are definable.
Let \(\Ac\) be a definable family of complex-valued
real-analytic functions on a common ray \(I=(x_0,\infty)\).
This means that the parameter set and the joint evaluation
map on its product with \(I\) are definable.
The oscillating factors in \eqref{eq:signal} need not be
definable.

Call real polynomials \(P_j\) \emph{separated} if
\begin{equation}\label{eq:sep}
 P_i-P_j\notin\R+\Q[t]\qquad(i\ne j).
\end{equation}
For a list of separated phases, call \(M\ge1\) a
\emph{clearing modulus} if
\begin{equation}\label{eq:decomp}
 P_j(t)=c_j+R_j(t)+\theta\cdot B_j(t),\qquad
 M R_j\in t\Z[t],\qquad B_j\in t\Z[t]^q ,
\end{equation}
where \(c_j\in\R\) and \(1,\theta_1,\dots,\theta_q\) are
linearly independent over \(\Q\). To find such an \(M\), extend \(1\) to a basis of the rational span of \(1\) and the
nonconstant coefficients, rescale the other basis elements
to clear their denominators and clear the remaining rational
parts by \(M\). The \(B_j\) are distinct. One can first subtract
any common phase without changing the zero set.

For integers \(k,m\ge1\) set
\begin{equation}\label{eq:delta}
 \delta(1,m)=1/m,\qquad
 \delta(k,m)=\delta(k-1,m!)/m\quad(k\ge2).
\end{equation}

\begin{thm}\label{thm:main}
Let \(P_1,\ldots,P_m\) be separated real polynomials of degree
at most \(k\), and take \(a_1,\ldots,a_m\in\Ac\), none
identically zero. In every interval \(J\subset I\) of \(H\ge1\)
consecutive integers,
\begin{equation}\label{eq:power}
 \#\{n\in J:\text{\eqref{eq:signal} holds}\}
 \le C(\Ac,k,m) M^{\delta(k,m)} H^{1-\delta(k,m)} .
\end{equation}
Here \(M\) is any clearing modulus. The constant is uniform in
\(q,\theta,B_j,R_j,c_j\), all amplitude parameters and the
location of \(J\). For linear phases one may omit the factor
\(M^{\delta(k,m)}\).
\end{thm}

A pair of shifted equations already gives information.
For \(m=2\) and linear phases, two zeros at distance \(h\)
force the ratio of the two amplitudes to change by a prescribed
unit complex number under translation by \(h\). This relation
cannot hold identically. Its number of solutions is bounded
independently of \(h\). Counting pairs gives \(O(\sqrt H)\).
For general \(m\) we use a determinant of translates. In higher
degree the determinant lowers the degree of the phases.
A rearrangement argument preserves a nonzero term for every
strictly increasing choice of shifts.

\subsection{Algebraic functions at integer points}
Our second result concerns the field of meromorphic functions
\begin{equation}\label{eq:field}
 \La=\C\bigl(z,e(g_1(z)),\ldots,e(g_N(z))\bigr),
 \qquad g_i\in\C(z).
\end{equation}
All functions are considered off the finite set of poles of the
\(g_i\). Values in \(\La\) are interpreted as meromorphic germs. For example, \((e(z)-1)/(e(2z)-1)\) has value
\(1/2\) at every integer by cancellation.
For \(B\in\La[W]\) we call \(B\) \emph{usable} at \(n\) if all
coefficients are regular there and \(B(n,W)\) is a nonzero
polynomial. A nonempty finite list of such polynomials will
be called a list of tables. The choice of a usable table and of
one of its roots may depend arbitrarily on \(n\).

\begin{thm}\label{thm:branch}
Fix the generators in \eqref{eq:field}. There is a modulus
\(M\ge1\) with the following property.
Let \(Q\in\C(z)[W]\) be monic irreducible of degree \(b\ge1\),
and fix finitely many tables \(B_i\in\La[W]\).
There exist \(\eta>0\) and a set \(E\subset\N\) with
\begin{equation}\label{eq:exception}
       \sup_{L\ge0}\#\big(E\cap(L,L+H]\big)\ll H^{1-\eta}
                   \qquad(H\ge1)
\end{equation}
such that on each residue class modulo \(M\), outside \(E\),
each table has one fixed behavior among the following.
\begin{enumerate}
\item it is unusable,
\item it is usable and has no root in common with \(Q(n,W)\), or
\item it is usable and \(Q(n,W)\) divides \(B_i(n,W)\).
\end{enumerate}
If the positive-degree coefficients in the real parts of the
polynomial parts of all \(g_i\) are rational, \(E\) can be
taken finite.
\end{thm}

Thus exact success of the list agrees with a periodic set away
from \(E\), even for an arbitrary prescribed choice of one branch
at each integer. Success means that the prescribed value is a root of some
usable table. If \(\deg_W B_i<b\) for every \(i\), success
is confined to \(E\). In particular, a fixed finite list needs
degree at least \(b\) to recover \(n^{a/b}\) on a set of positive
upper Banach density when \(\gcd(a,b)=1\), \(b>1\). The single
table \(W^b-z^a\) attains this degree.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Target & An equation attaining the bound & Minimum degree in \(W\)\\
\midrule
\(\sqrt n\)     & \(W^2-z=0\)   & 2\\
\(\sqrt[3]{n}\) & \(W^3-z=0\)   & 3\\
\(\sqrt[5]{n}\) & \(W^5-z=0\)   & 5\\
\(n^{2/5}\)     & \(W^5-z^2=0\) & 5\\
\(n^{7/13}\)    & \(W^{13}-z^7=0\) & 13\\
\bottomrule
\end{tabular}
\end{center}
The minimum is taken over fixed finite lists and refers to the largest
degree among their tables. We require the prescribed value to occur
among the roots at \(z=n\) on a set of positive upper Banach density.
Selecting that root from the others is a separate problem.

\subsection{Related results}
Evertse, Schlickewei and Schmidt give a uniform bound for
the number of zeros of a nondegenerate simple recurrence
\cite[Theorem~1.2]{ESS}. We apply their theorem to constant
matrices obtained as limits of normalized shifted amplitudes.
For polynomial phases with rational-function amplitudes,
the dynamical Mordell--Lang theorem for \'etale maps
\cite[Theorem~1.3]{BGT} implies finiteness under
\eqref{eq:sep}. We give the reduction in
Section~\ref{sec:finite}. Scanlon uses o-minimality to study
return sets in real-analytic dynamics \cite{Scanlon}. In our argument o-minimality controls
the coefficients, while the polynomial oscillations are
handled by translations on the integers.
The example in Section~\ref{sec:infinite} shows why a general
finiteness theorem would fail here.

The specialization in Theorem~\ref{thm:branch} retains
proper rational tails inside the exponential, takes account
of poles and applies to arbitrary irreducible \(Q\).
The proof identifies a purely transcendental residue field
on every class. For the weaker requirement of approximate size,
Section~\ref{sec:size} derives a density bound from polynomial
equidistribution and gives examples precluding a power bound.

\section{Determinants for linear phases}\label{sec:linear}
Two consequences of o-minimality enter the proof.
A nonzero member of \(\Ac\) has finitely many zeros on \(I\), since an interval of zeros would imply identical vanishing.
The bound is uniform by uniform finiteness for definable
families \cite[p.~11]{Pila}, applied after removing the
parameters giving the zero function. Also, a definable
real-valued function on a tail has a limit in the extended real
line. Indeed, distinct lower and upper limits would give two
disjoint unbounded definable subsets of the line by taking
values on either side of an intermediate level.

Both facts apply after replacing \(\Ac\) by any family formed
by a bounded number of sums and products of functions
\(c\,a(t+h)\), \(a\in\Ac\), \(c\in\C\), \(h\ge0\).
We allow arbitrary real and imaginary parts of \(c\) and real
shifts as parameters. In particular, a value \(e(P(h))\)
can serve as a constant without requiring definability in
\(P,h\).

\begin{lem}\label{lem:vander}
Let \(\lambda_1,\ldots,\lambda_b\in\C^*\) have pairwise
quotients that are not roots of unity. Given \(b\) strictly
increasing integer exponents \(h_i\) in a set of \(H\) integers,
consider the determinant
\[
              \det(\lambda_j^{h_i})_{1\le i,j\le b}.
\]
For \(b\ge2\) it vanishes for \(O_b(H^{b-1})\) tuples,
or \(O_b(H^{b-2})\) tuples if the first exponent is fixed.
For \(b=1\) it never vanishes.
\end{lem}
\begin{proof}
The first row is nonzero. At the first dependent row, choose
a nonzero linear functional annihilating the preceding rows.
The next exponent \(h\) must satisfy
\(\sum c_j\lambda_j^h=0\), with coefficients fixed by the
preceding rows. After dropping zero coefficients there are
\(O_b(1)\) choices by \cite[Theorem~1.2]{ESS}.
Indeed, a full arithmetic progression of zeros is excluded by
the ordinary Vandermonde determinant on the corresponding
powers of the bases. For one or two nonzero coefficients the
bound is immediate. Sum over the position of the first
dependent row and choose the other exponents freely.
\end{proof}

\begin{prop}\label{prop:linear}
Suppose \(P_j(t)=\alpha_j t\) with \(\alpha_i-\alpha_j\)
irrational for \(i\ne j\). On any progression of \(H\) integers
in \(I\) with positive integer step, the zero count in
\eqref{eq:signal} is \(O_{\Ac,m}(H^{1-1/m})\).
\end{prop}
\begin{proof}
For \(m=1\) this is uniform finiteness. Take \(m\ge2\) and
shifts \(0=h_1<\dots<h_m\), all multiples of the step and
at most \(H-1\) steps apart from zero. Write
\begin{equation}\label{eq:linD}
 D_h(t)=\det\big(a_j(t+h_i)e(\alpha_j h_i)\big)_{i,j=1}^m.
\end{equation}
If \(t+h_i\) are all zeros in \eqref{eq:signal}, the matrix
annihilates \((e(\alpha_j t))_j\).
Each determinant that is not identically zero has a uniformly
bounded number of real zeros. We bound the number of
identically zero determinants.

Beyond the last zeros of the amplitudes put
\[
 d_j(t)=\frac{a_j(t+1)}{a_j(t)},\qquad
 \rho_{jl}=\lim_{t\to\infty}\left|\frac{d_j(t)}{d_l(t)}\right|
                    \in[0,\infty].
\]
Each \(a_j(t)/|a_j(t)|\) tends to a unit complex number.
Consequently \(d_j(t)/|d_j(t)|\to1\).
Group indices by \(0<\rho_{jl}<\infty\) and order the groups
so that \(\rho_{jl}=0\) when \(j\) is in an earlier group
than \(l\). These are equivalence classes with a total order
because the ratios multiply. Permute columns into this order.
Give each group a consecutive block of rows of its size,
in increasing shift order.

For a group with representative \(b\), divide each of its
rows \(i\) by \(a_b(t+h_i)\), and each of its columns \(j\)
by \(a_j(t)/a_b(t)\). On that diagonal block the entries
converge, for fixed shifts, to
\begin{equation}\label{eq:lambda}
       \big(\rho_{jb}\,e(\alpha_j)\big)^{h_i}.
\end{equation}
This follows by multiplying \(d_j(t+u)/d_b(t+u)\)
for \(0\le u<h_i\).

In the expansion of the normalized determinant, a permutation
using an off-block entry has an inversion between groups.
If row \(i\) precedes row \(i'\) and columns \(l,j\)
occur there with \(j\) in an earlier group than \(l\),
the ratio in modulus of the term to the term with these
two columns exchanged is
\[
  \left|\frac{a_l(t+h_i)a_j(t+h_{i'})}
              {a_j(t+h_i)a_l(t+h_{i'})}\right|
   =\prod_{u=h_i}^{h_{i'}-1}\left|\frac{d_j(t+u)}{d_l(t+u)}\right|
      \longrightarrow0 .
\]
The row and column divisors cancel in this ratio.
Sorting the groups by adjacent exchanges ends at a term with
a finite nonzero limit. Hence every off-block term tends to
zero. The normalized determinant tends to the product of
the block determinants in \eqref{eq:lambda}.

Within each block, a quotient of two bases either has
modulus different from one or has irrational argument in
turns. Lemma~\ref{lem:vander} bounds the number of choices
making some block singular by \(O_m(H^{m-2})\), including
the choices of shifts in the other blocks and using \(h_1=0\).
This argument takes a limit only for each fixed tuple.
No uniform rate of convergence is required.

Write \(Z\) for the zero count. Count increasing \(m\)-tuples
of zeros by their first point and the shifts from that point.
There are at most \(H\) first points for an exceptional tuple
of shifts and \(O_{\Ac,m}(1)\) for any other. Thus
\[
     \binom Zm\ll_{\Ac,m} H^{m-1}+H H^{m-2}.
\]
This proves the claim, including \(Z<m\).
\end{proof}

\begin{rem}\label{rem:elementary}
One can avoid the recurrence theorem at the cost of replacing
\(1/m\) by \(2^{1-m}\). For each positive shift \(h\), eliminate
the first phase between the equations at \(t\) and \(t+h\).
The new amplitudes, indexed by \(j>1\), are
\[
 e((\alpha_j-\alpha_1)h)a_j(t+h)a_1(t)
               -a_j(t)a_1(t+h).
\]
None is identically zero because the direction of \(a_j/a_1\)
has a limit, whereas the displayed constant phase differs
from one. The new amplitudes belong to a fixed definable family.
Induct on \(m\) and sum the bounds for the intersections over
all positive shifts to bound \(\binom Z2\).
\end{rem}

\section{Degree descent and infinite zero sets}
\subsection{Formal phases}
Let \(\theta\) be as in \eqref{eq:decomp}.
Consider a finite sum
\[
      \sum_B f_B(t) [B],\qquad B\in t\Z[t]^q,\quad
                [B][B']=[B+B'],
\]
with complex-valued real-analytic coefficients on \(I\).
These sums form an integral domain. Indeed, at each fixed
degree bound this is a Laurent polynomial ring over a domain,
by analytic uniqueness on a connected interval. Evaluation
means replacing \([B]\) by \(e(\theta\cdot B(t))\). A shift by
\(h\in\Z_{\ge0}\) acts formally by
\[
 f_B(t)[B]\longmapsto
 f_B(t+h)e(\theta\cdot B(h))[B(t+h)-B(h)] .
\]
The action preserves nonzero sums since distinct exponents
remain distinct. We use this algebra to certify a nonzero
coefficient before estimating any zero count.

\begin{lem}\label{lem:descent}
Suppose \(k\ge2\), and consider a nonzero formal sum with
\(m\) terms of degree at most \(k\), grouped as
\[
                   \sum_{g=1}^s[b_g t^k]F_g(t),
\]
where the \(b_g\in\Z^q\) are distinct, each \(F_g\ne0\)
has degree at most \(k-1\) in its exponents and \(s\ge2\).
For any \(0=h_1<\cdots<h_s\) in \(\Z\), the determinant
\begin{equation}\label{eq:descent}
 D_h(t)=\det\left(
 e\big(\theta\cdot b_g\,h_i^k\big)
 [b_g((t+h_i)^k-t^k-h_i^k)]\, F_g(t+h_i)
                    \right)_{i,g=1}^s
\end{equation}
is a nonzero formal sum of degree at most \(k-1\)
with at most \(m!\) terms. Here \(F_g(t+h_i)\) denotes the
formal shift. If the evaluated original sum vanishes at all
\(t+h_i\), the evaluated determinant vanishes at \(t\).
\end{lem}

\begin{proof}
The evaluated matrix annihilates the column with entries
\(e(\theta\cdot b_g t^k)\) under the stated vanishing condition.
Degree descent is immediate from the binomial formula.
If \(m_g\) counts terms in \(F_g\), the expansion has at most
\(s!\prod_g m_g\le m!\) terms, since the multinomial
coefficient \(m!/\prod_g m_g!\) is at least \(s!\).

For nonvanishing, choose a real linear form \(l\) on \(\R^q\)
separating the \(b_g\). Give each formal exponent \(B\)
weight \(l([t^{k-1}]B)\), where the square brackets here mean
coefficient extraction. The maximum weight in a product of
nonzero sums is the sum of their maximum weights because the product
of the two highest-weight parts is nonzero in the domain.
A shift of \(F_g\) leaves its maximum weight \(w_g\) unchanged.
Thus the maximum in the term of a permutation \(\sigma\) is
\[
             \sum_g w_g+k\sum_i h_i\,l(b_{\sigma(i)}).
\]
Strict rearrangement makes the largest of these numbers unique.
Its entire highest-weight part survives in \(D_h\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First let \(R_j=0\) in \eqref{eq:decomp} and absorb all constant
phases into the amplitudes. We prove the bound with \(M=1\)
on any progression of length \(H\) and positive integer step,
uniformly in the step. Proposition~\ref{prop:linear} proves
the case \(k=1\). For \(m=1\) use uniform finiteness.
Group terms by their leading coefficient vector at degree
\(k\). If \(s=1\), divide by the common phase of degree \(k\)
and use induction. Otherwise choose \(s\) increasing zeros
and subtract the first from the others. This gives at most
\(H^{s-1}\) shift tuples including the initial zero. For
each tuple Lemma~\ref{lem:descent} applies. After collecting
terms, each coefficient of its determinant belongs to a
fixed definable family of sums of at most \(m!\) products of
at most \(m\) translates times arbitrary complex constants.
Drop identically zero coefficients. All remaining phase
differences have an irrational nonconstant coefficient by
independence of \(1,\theta_1,\ldots,\theta_q\).

The savings in \eqref{eq:delta} are nonincreasing in \(m\).
By induction, with \(Z\) denoting the original zero count,
\[
 \binom Zs\ll_{\Ac,k,m}
        H^{s-1} H^{1-\delta(k-1,m!)}.
\]
Since \(s\le m\), this proves the assertion for \(M=1\).
In general split \(J\) by residue class modulo \(M\).
Each \(e(R_j(n))\) is constant on a class. Apply the
progression bound and sum using concavity, with
\(\sum_a H_a=H\) for the lengths \(H_a\) of the nonempty
classes. When \(m=1\) use uniform finiteness directly.
The final assertion for linear phases follows by applying
Proposition~\ref{prop:linear} before splitting.
\end{proof}

\subsection{An infinite set of coincidences}\label{sec:infinite}
We use \(\Rn\), the real field with restricted real-analytic
functions, and its expansion \(\Rne\) by the exponential
function. These structures are o-minimal
\cite{DMM,DM}.

\begin{prop}\label{prop:infinite}
For every integer \(k\ge1\) there exist \(\alpha\in\R\setminus\Q\)
and an entire function \(f\), real on \(\R\), with
\(f(0)=0,\ f'(0)=1\), such that
\[
                 e(\alpha n^k)-e(f(1/n))=0
\]
for infinitely many positive integers \(n\). Both amplitudes
are definable in \(\Rn\) on \((1,\infty)\).
\end{prop}
\begin{proof}
Put \(f_0(z)=z,\ \alpha_0=0\). We choose
\(1<n_1<n_2<\dots\), real polynomials \(f_j\), real numbers
\(\alpha_j\) and integers \(b_i\) so that
\[
       \alpha_j n_i^k-b_i=f_j(1/n_i)\qquad (i\le j).
\]
For a candidate \(n_j\), take \(b_j\) to be a nearest integer
to \(\alpha_{j-1}n_j^k-f_{j-1}(1/n_j)\), and put
\[
  \alpha_j=\frac{b_j+f_{j-1}(1/n_j)}{n_j^k},
       \qquad |\alpha_j-\alpha_{j-1}|\le (2n_j^k)^{-1}.
\]
Choose \(R_j(z)=z^2(z-1/n_j)U_j(z)\) with
\(R_j(1/n_i)=n_i^k\) for \(i<j\). Take \(U_1=0\)
and otherwise interpolate \(U_j\) at the old points with
degree at most \(j-2\). Its prescribed values remain bounded
as \(n_j\to\infty\) with the old points fixed. Thus \(R_j\)
is bounded on \(|z|\le j\) uniformly for all sufficiently
large \(n_j\). Choose \(n_j\) so large that both
\(|\alpha_j-\alpha_{j-1}|\) and the norm of
\((\alpha_j-\alpha_{j-1})R_j\) there are at most \(2^{-j}\),
and set
\[
                f_j=f_{j-1}+(\alpha_j-\alpha_{j-1})R_j .
\]
The new identity holds because \(R_j(1/n_j)=0\), and the
old ones persist. Take limits, locally uniformly for the
functions. The resulting \(f\) has the prescribed first jet,
so \(f(1/n_i)>0\) for large \(i\) and \(f(1/n_i)\to0\).
The values \(\alpha n_i^k-b_i\) cannot then lie in a fixed
discrete subgroup of \(\R\). Hence \(\alpha\) is irrational.
The real and imaginary parts of \(e(f(x))\) restricted to
\([0,1]\) are restricted analytic functions.
\end{proof}

\subsection{Rational amplitudes and polynomial phases}\label{sec:finite}
For comparison, let \(a_j\in\C(t)^*\).
After clearing denominators, the integer zeros of
\eqref{eq:signal} on a positive ray form a finite union of
progressions and a finite set, up to finitely many points.
Indeed, use coordinates \(t\) and
\(u_{j,l}=e(\Delta^l P_j(t))\) for \(0\le l\le k\), where
\(\Delta P(t)=P(t+1)-P(t)\). Translation is the algebraic
automorphism
\[
 t\mapsto t+1,\qquad
 u_{j,l}\mapsto u_{j,l}u_{j,l+1}\ (l<k),\qquad
 u_{j,k}\mapsto u_{j,k}
\]
on the product of a line and a torus. The initial point is
given by \(t=0\) and the indicated phase values. The equation
after clearing denominators defines a closed subvariety.
Apply \cite[Theorem~1.3]{BGT}. The time coordinate separates
all iterates. Under \eqref{eq:sep}, Theorem~\ref{thm:main}
excludes an infinite progression, so the zero set is finite.
The progression conclusion also holds for complex polynomial
exponents, since their exponentials are nonzero torus
coordinates.

\section{Specialization of rational exponentials}\label{sec:special}
We prove Theorem~\ref{thm:branch}. First separate the
relations that hold identically from those that hold only
on a progression.

\subsection{The surviving variables}
Use the quotient of additive groups
\[
                 \C(z)\big/\big(\C+\Q[z]\big).
\]
The subgroup generated by the classes of the \(g_i\) is free
abelian of finite rank \(r\). The quotient is a rational vector
space and the subgroup is finitely generated.
Choose a basis with representatives \(G_1,\dots,G_r\)
in the integer span of the \(g_i\). Write
\begin{equation}\label{eq:basis}
          g_i=c_i+q_i+\sum_{\nu=1}^r m_{i\nu}G_\nu,
 \qquad c_i\in\C,\quad q_i\in t\Q[t],\quad m_{i\nu}\in\Z,
\end{equation}
using \(t\) also for a rational-function variable.
On the real ray write
\begin{equation}\label{eq:tail}
 G_\nu(t)=P_\nu(t)+\ii U_\nu(t)+\gamma_\nu+R_\nu(t)
\end{equation}
where \(P_\nu,U_\nu\in t\R[t]\), \(\gamma_\nu\in\C\),
and \(R_\nu\) is proper rational, tending to zero at infinity.
Choose a decomposition
\(P_\nu=Q_\nu+\theta\cdot B_\nu\)
as in \eqref{eq:decomp} simultaneously for all \(\nu\), without
requiring separation. Take \(M\) clearing the denominators of
the \(q_i\) and \(Q_\nu\). This \(M\) works for the whole field.
Set
\[
  T(n)=\big(e(G_1(n)),\ldots,e(G_r(n))\big),\qquad
  K=\C(t)(T_1,\ldots,T_r)
\]
where the \(T_\nu\) in \(K\) are independent indeterminates.
For \(r=0\) take \(K=\C(t)\).

\begin{lem}\label{lem:expind}
If \(H_1,\ldots,H_l\in\C(t)\) have pairwise nonconstant
differences, the \(e(H_j)\) are linearly independent over
\(\C(t)\).
\end{lem}
\begin{proof}
Divide a shortest nontrivial relation by one of its terms and
differentiate. The constant term disappears. Minimality forces
\(\mathrm d r/r=-2\pi\ii\,\mathrm d(H_j-H_1)\) for each
remaining rational multiplier \(r\ne0\). At a pole of
\(H_j-H_1\) on the projective line the right side has order
of pole at least two, while the left side has at most a simple
pole.
\end{proof}

\begin{lem}\label{lem:test}
For any fixed nonzero Laurent polynomial
\(A\in\C(t)[T_1^{\pm1},\ldots,T_r^{\pm1}]\), the positive
integers where \(A(n,T(n))\) vanishes or is undefined satisfy
\eqref{eq:exception}. They form a finite set if all \(P_\nu\)
are rational polynomials, or if all \(G_\nu\) are polynomials.
\end{lem}
\begin{proof}
Fix a class \(a\bmod M\). In
\(A=\sum_u r_u(t)T^u\), group the terms according to the
vector polynomial \(B=\sum u_\nu B_\nu\). Remove
\(e(\theta\cdot B(t))\) from each group, and replace
the periodic part by its value on the class.
The remaining amplitude is
\begin{equation}\label{eq:ampl}
 a_B(t)=\sum_{u:\,\sum u_\nu B_\nu=B}
  r_u(t)\,e\left(\sum_\nu u_\nu Q_\nu(a)\right)
           e\left(\sum_\nu u_\nu
             \big(\ii U_\nu(t)+\gamma_\nu+R_\nu(t)\big)\right).
\end{equation}
This is real analytic and definable in \(\Rne\) on a common
ray. Indeed, the oscillatory tails are analytic in \(1/t\)
near zero, and the remaining growth factors use only real
exponentiation. A nonempty group cannot vanish identically.
Otherwise Lemma~\ref{lem:expind} gives two different exponents
\(u,v\) with constant difference in the last exponential.
Since their \(B\)'s coincide, this puts
\(\sum (u_\nu-v_\nu)G_\nu\) in \(\C+\Q[t]\),
contrary to the choice of basis.

Distinct groups have separated phases. Apply
Theorem~\ref{thm:main} to the sum on the ray, and restrict its
zeros to the class. The number of classes is fixed.
When all the real polynomial parts are rational one can take
a single group and apply o-minimality. If all \(G_\nu\) are
polynomials, clearing denominators in \(A\) and using the
automorphism in Section~\ref{sec:finite} gives a finite union
of progressions and a finite set. The interval estimate rules
out any infinite progression.
\end{proof}

\subsection{The residue field}
A direct substitution \(e(g_i(n))=e(c_i+q_i(a))T(n)^{m_i}\)
does not by itself specify the value of a fraction whose
numerator and denominator both vanish. We retain a local
parameter \(u\). Write \(\exp\) of a series in \(uK[[u]]\)
for its formal exponential.

\begin{prop}\label{prop:spec}
For each class \(a\bmod M\) there is an embedding
\(\sigma_a:\La\hookrightarrow K((u))\) given by
\begin{align}
 \sigma_a(z)&=t+u,\label{eq:embed}\\
 \sigma_a(e(g_i(z)))&=
  e(c_i+q_i(a))\,T^{m_i}
      \exp\big(2\pi\ii(g_i(t+u)-g_i(t))\big).\notag
\end{align}
For the restricted \(u\)-adic valuation the residue field is
exactly \(K\). For any fixed finite subset of \(\La^*\) there
is an exceptional set as in \eqref{eq:exception} such that,
on this class outside that set, every \(f\) in the subset
satisfies
\begin{align}
 \ord_{z=n} f&=\ord_u\sigma_a(f)=:v,\label{eq:order}\\
 \lim_{z\to n}(z-n)^{-v}f(z)
       &=\big([u^v]\sigma_a(f)\big)(n,T(n))\ne0 .\notag
\end{align}
Either finiteness condition in Lemma~\ref{lem:test} suffices
for a finite exceptional set here.
\end{prop}

\begin{proof}
Begin with Laurent polynomials in the exponential generators
over \(\C(z)\). The proposed image has coefficients in
\(\C(t)[T_1^{\pm1},\ldots,T_r^{\pm1}]\). At every sufficiently
large integer \(n\equiv a\bmod M\), substituting
\((n,T(n))\) into these coefficients gives the Taylor
series of the original expression at \(n\), in the variable
\(u=z-n\). The threshold for \(n\) is independent of the
order of the coefficient. All denominators in the Taylor
coefficients come from the original rational functions and
their derivatives, with the same finite set of possible poles.

If the original expression is identically zero, every
coefficient vanishes at all such integers, hence is zero by
Lemma~\ref{lem:test}. Conversely, if the image series vanishes,
all derivatives vanish at any one such integer. Analytic
uniqueness implies identical vanishing. Thus the map is
well-defined and injective on the ring and extends to its
fraction field. The residue of \(z\) is \(t\).
Since every \(G_\nu\) is an integer combination of the \(g_i\),
the residue of \(e(G_\nu)\) is \(T_\nu\). The corresponding
combination of \eqref{eq:basis} has precisely the basis vector
as its integer part and zero total constant and rational part.
These residues generate \(K\).

For each nonzero numerator and denominator in a presentation of
\(f\) take its first nonzero formal coefficient. All earlier
coefficients are identically zero and this coefficient remains
nonzero at every sufficiently large integer in the class outside
a set satisfying \eqref{eq:exception}, by Lemma~\ref{lem:test}.
Division gives \eqref{eq:order}. A finite union of such sets
satisfies the same type of bound, with the minimum exponent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:branch}]
Work on one class and give zero coefficients valuation \(+\infty\).
If some coefficient has negative valuation, or if all have
positive valuation, the table is generically unusable by
Proposition~\ref{prop:spec}. Otherwise take its coefficientwise
residue \(\overline B\in K[W]\), a nonzero polynomial.
Outside the indicated exceptional set the actual specialized
polynomial is obtained by evaluating these residues at
\((n,T(n))\). The polynomial \(Q(t,W)\) remains irreducible
over \(K\) because this field is purely transcendental over
\(\C(t)\).

If \(Q\) divides \(\overline B\), specialize the division
identity, excluding zeros of the finitely many denominators
by Lemma~\ref{lem:test}. If it does not, a B\'ezout identity
over \(K[W]\) specializes in the same way and excludes
any common root. Exclude also the finitely many poles of
the coefficients of \(Q\), and its discriminant zeros if
necessary. Take the union over all tables and classes.
\end{proof}

\begin{cor}\label{cor:deg}
For a monic irreducible \(Q\) as above, the least degree of a
fixed finite list that admits a prescribed branch on a set of
positive upper Banach density is \(\deg_W Q\). The degree is unchanged if any root will do.
\end{cor}
\begin{proof}
The upper Banach density of \(E\) is the limit superior of the
left side of \eqref{eq:exception} divided by \(H\), hence zero.
A lower-degree usable table cannot contain \(Q(n,W)\).
Conversely use \(Q\) itself. For the fractional power assertion
in Section~\ref{sec:intro}, adjoining a root of \(W^b-t^a\)
gives \(\C(t^{1/b})\) by B\'ezout's identity on \(a,b\).
This extension has degree \(b\), for example by Eisenstein
applied to \(W^b-t\).
\end{proof}

\begin{ex}[Residues and branches]\label{ex:residues}
For \(Q=W^2-t\) consider
\[
 B(z,W)=W^2-z+\frac{e(z)-1}{e(2z)-1}
                         -\frac12+e(z/2)-1.
\]
It is usable at every integer. At even integers \(B(n,W)=Q(n,W)\),
whereas at odd integers \(B(n,W)=Q(n,W)-2\). The formal
parameter in \eqref{eq:embed} computes the quotient of the
two vanishing terms before evaluating the parity factor.
\end{ex}

\begin{rem}[Differentials at integer arguments]
Paper~74 of this series \cite{H74} studies the number of
logarithmic sine measurements needed to recover a general point and
a tangent vector by rational operations. Here we evaluate the same
differentials on the line at integers and ask what degree an equation
in the observed data needs to admit an algebraic branch as a root.
The field \(\La\) is closed under differentiation. In particular,
for any nonconstant generator \(g\) the coefficient
\[
    \pi\cot(\pi g(z))g'(z)
      =\pi\ii\,g'(z)\frac{e(g(z))+1}{e(g(z))-1}
\]
and all its fixed-order derivatives lie in \(\La\).
Complex conjugates on the real axis are included by adjoining
the finitely many arguments \(-\overline{g(\bar z)}\).
Thus finite rational combinations of these measurements,
including removable values, fall under the same degree
bound. Both the arguments and the list must be fixed before
the integer input is specified.
\end{rem}

\subsection{Auxiliary variables and successive choices}
The whole-branch conclusion also controls algebraic descriptions
with auxiliary variables. At a positive integer \(n\), let
\(D_n\subset\C\) be described by a fixed formula in the language
of fields with parameters given by the regular values of
finitely many elements of \(\La\). Quantifiers range over
\(\C\). Set \(D_n=\varnothing\) if a required parameter has a
pole. Use a separate formula for each choice of required parameters.

\begin{prop}\label{prop:formula}
For \(Q\) as in Theorem~\ref{thm:branch}, fix such a formula.
On each residue class modulo the same \(M\), outside a set
satisfying \eqref{eq:exception}, either \(D_n\) contains
every root of \(Q(n,W)\) or it contains none, with the same
alternative throughout the class. In particular, if \(\#D_n<b\)
for all \(n\), the set of integers with any match satisfies
\eqref{eq:exception}.
\end{prop}
\begin{proof}
Here is the elementary elimination step. To eliminate one
existentially quantified variable \(Y\), distribute into a
finite union of conjunctions
\[
          f_i(Y)=0\quad(1\le i\le l),\qquad g(Y)\ne0 ,
\]
multiplying all inequations into one. The coefficients are
polynomials in the remaining variables and parameters.
Split according to degrees in \(Y\), allowing the zero
polynomial. If all \(f_i\) vanish identically, a choice exists
exactly when \(g\) is not the zero polynomial. Otherwise form
the monic greatest common divisor \(F\) of the nonzero \(f_i\).
The Euclidean algorithm uses finitely many branches according
to the degrees of the remainders. In each branch denominators
are known to be nonzero. With \(d=\deg F\), a choice exists
exactly when \(d\ge1\) and \(F\) does not divide \(g^d\).
This is a coefficient test after denominators are cleared.
Negation handles universal quantifiers.

After elimination only a finite Boolean combination of tests
\(B(n,W)=0\) remains. First fix parameter regularity by
Proposition~\ref{prop:spec}. Each test on regular parameters
is identically true for a zero specialized polynomial.
For every other polynomial, Theorem~\ref{thm:branch}
determines its truth value simultaneously on all roots of
\(Q(n,W)\) throughout the class, up to the stated exceptions.
Take a finite union of the exceptional sets and exclude
discriminant zeros.
\end{proof}

\begin{cor}\label{cor:tree}
Consider finitely many fixed finite procedures. A procedure
uses field operations on the parameters and successive choices
of a root of a nonzero univariate polynomial, whose coefficients
use the parameters and the preceding choices. At a division by
zero or an identically zero specialized equation the path is
discarded. Suppose each procedure, with all root choices allowed,
has fewer than \(b\) possible outputs at each integer. Then the
integers where any choice in any procedure returns a root of
\(Q(n,W)\) satisfy \eqref{eq:exception}.
\end{cor}
\begin{proof}
Use a separate formula as in Proposition~\ref{prop:formula}
for each fixed path, quantifying the intermediate values and
retaining the nonvanishing tests. Its outputs are a subset of
those of the procedure. Apply the proposition separately and
take the union. Arbitrary restrictions on the choices can
only decrease the success set.
\end{proof}

For a chain with degree bounds \(d_1,\dots,d_l\), the product
\(\prod d_i\) bounds the number of outputs. For example,
suppose a chain returns a tuple \((w_j)_j\) with
\(w_j^{b_j}=n\), and set \(L=\operatorname{lcm}_j b_j\).
Choose integers \(u_j\) with \(\sum_j u_j L/b_j=1\).
Then \((\prod_j w_j^{u_j})^L=n\). A product of degrees less
than \(L\) confines successful tuples to an exceptional set
as above. One choice of an \(L\)-th root followed by raising
it to the powers \(L/b_j\) attains the bound.

\section{Approximation in modulus}\label{sec:size}
The size of a root involves cancellation between terms that
may be close without being equal. We obtain a uniform density
statement in place of \eqref{eq:exception}.

\begin{thm}\label{thm:size}
Let \(a\in\Z,\ b>1,\ \gcd(a,b)=1\), and \(\alpha=a/b\).
Take a fixed finite list of tables over \(\La\) of degrees
strictly below \(b\). For fixed \(0<c<C<\infty\), let
\(S\) consist of those positive integers \(n\) at which some
usable table admits a root \(w\) satisfying
\begin{equation}\label{eq:size}
                   c n^\alpha\le |w|\le C n^\alpha .
\end{equation}
Then
\[
  \lim_{H\to\infty}\ \sup_{L\ge0}\frac{\#(S\cap(L,L+H])}{H}=0.
\]
If every \(P_\nu\) in \eqref{eq:tail} is a rational polynomial,
\(S\) is finite.
\end{thm}

\begin{proof}
Use Proposition~\ref{prop:spec} to fix a residue class,
determine usable tables and replace their nonzero regular
values by rational functions of \(n,T(n)\) outside the
exceptional set. For each usable table clear all denominators,
excluding their zeros by Lemma~\ref{lem:test}. We may thus work
with nonzero coefficients \(A_j(n,T(n))\) of Laurent polynomial
form over \(\C(t)\). Omit indices with zero residue.

For a positive integer \(D\) at least the maximum of the
degrees of the \(B_\nu\) used after \eqref{eq:tail}, set
\[
        Y(n)=\big(e(\theta_i n^l)\big)_{1\le i\le q,\,1\le l\le D}
                         \in\T^{qD},\qquad \T=\{z\in\C:|z|=1\}.
\]
After fixing the periodic factors, each term of a coefficient is
\[
      \exp(V(n))\,Y(n)^u\, f(1/n),
\]
where \(V\) is a real polynomial with zero constant term,
\(u\) is an integer vector and \(f\) is meromorphic at zero.
Here \(V\) comes from the imaginary polynomial parts in
\eqref{eq:tail}. The rational tails contribute to \(f\).
Combine equal pairs \((V,u)\) and discard zero germs.
Lemma~\ref{lem:test} ensures that some term survives.
Among surviving terms choose the largest \(V\) in eventual
order, then the highest power of \(n\) in the corresponding
Laurent expansions. This gives
\begin{equation}\label{eq:leading}
 A_j(n,T(n))=\exp(V_j(n)) n^{k_j}
          \big( H_j(Y(n))+O(n^{-1})\big),
\end{equation}
with \(k_j\in\Z\) and \(H_j\) a nonzero Laurent polynomial
on the torus. Smaller exponential scales are negligible against
any fixed power of \(n\). The error is uniform in the torus
variables.

Along \(n=a_0+M l\) the points \(Y(n)\) are equidistributed
on the torus, uniformly over the starting index of any
interval of consecutive \(l\)'s. To see this, every nontrivial
character gives a polynomial phase in \(l\) with irrational
leading coefficient. The uniform estimate for its normalized
sum in degree one follows from a geometric progression.
In higher degree replace the sum by the mean of its first
\(R\) translates with error \(O(R/H)\) on a length-\(H\)
interval. Cauchy--Schwarz bounds the squared modulus of this
mean by \(1/R\) plus normalized correlations for fixed distinct
shifts, each tending to zero uniformly by induction on degree.
Let \(H\) and then \(R\) tend to infinity. Approximate
continuous functions by trigonometric polynomials.

Each \(H_j\) has zero set of Haar measure zero by univariate
root counting and Fubini's theorem. For every \(\eps>0\)
therefore, we can discard a set of relative upper Banach
density at most \(\eps\) on the class so that all the finitely
many \(|H_j|\) are bounded below by one positive constant.
Indeed, cover their zero sets by a continuous majorant equal
to one on smaller neighborhoods with integral at most \(\eps\).
If the torus is trivial, no such discard is needed.

Under \eqref{eq:size} the moduli of the nonzero terms of
the equation are now bounded above and below by positive
constant multiples of
\[
                    \exp(V_j(n)) n^{k_j+\alpha j}.
\]
Among indices with the same \(V_j\), the real exponents
\(k_j+\alpha j\) are distinct because equality would imply
\(b\mid j-j'\), impossible for distinct indices in
\(\{0,\ldots,b-1\}\). A single term dominates the sum
of the other moduli for all sufficiently large \(n\).
This excludes a root. Sum over classes and let \(\eps\)
tend to zero. With rational polynomial parts there are no
torus variables and the earlier exceptional sets are finite.
\end{proof}

\begin{prop}\label{prop:slow}
Fix \(0<c<1<C\) and any function \(\omega(H)>0\) tending
to zero on the positive integers. There is a single irrational
\(\xi\) for which the degree-one table
\[
               W-\frac{z(e(\xi z)-1)}{2\pi\ii}
\]
admits a root satisfying \eqref{eq:size} for \(\alpha=1/2\)
on more than \(\omega(H)H\) integers in some interval of
length \(H\), for arbitrarily large \(H\).
One may require at the same time that no estimate
\eqref{eq:exception} hold for this set.
\end{prop}

\begin{proof}
Choose \(\lambda>0\) with \((1+\lambda)^{3/2}<C\).
We construct \(\xi=\sum_{j\ge1}10^{-m_j}\) with
strictly increasing integers \(m_j\) whose gaps tend to
infinity. Write \(p_j/q_j\) for the \(j\)-th partial sum,
\(q_j=10^{m_j}\), and put
\[
 \epsilon_j=\xi-p_j/q_j,\quad
 X_j=\epsilon_j^{-2/3},\qquad H_j=\lfloor\lambda X_j\rfloor .
\]
After \(m_j\) is fixed, take \(m_{j+1}\) large enough that
\[
        H_j>q_j^{\,j},\qquad \omega(H_j)<1/(3q_j)
\]
for every possible remaining tail. This is possible because
\(10^{-m_{j+1}}\le\epsilon_j\le2\cdot10^{-m_{j+1}}\).
The resulting nonterminating expansion is not eventually
periodic. For multiples of \(q_j\) in \((X_j,X_j+H_j]\)
the root \(w\) satisfies
\[
 \frac{w}{\sqrt n}
   =\epsilon_j n^{3/2}\big(1+O(\epsilon_j n)\big)
   = (n/X_j)^{3/2}\big(1+O(X_j^{-1/2})\big)
\]
uniformly. Thus \eqref{eq:size} holds for large \(j\).
There are at least \(H_j/(2q_j)\) such multiples.
This proves both assertions because \(q_j<H_j^{1/j}\).
\end{proof}

\subsection*{Further questions}
The interval estimate for general amplitudes leaves open the
optimal exponent, even for two linear phases. It is also
natural to ask whether the exceptional set for exact
specialization in Theorem~\ref{thm:branch} can always be
taken finite. Proposition~\ref{prop:infinite} uses a freely
constructed analytic germ. It gives no counterexample for
exponentials of rational functions. Proposition~\ref{prop:slow}
concerns approximate size alone.

\subsection*{Computational verification}
The source archive contains five checks in \texttt{anc/}. Run
\texttt{python3 -B verify.py} there with SymPy installed.
The program \texttt{finite\_example.py} certifies the opening
counts by rational inequalities. Its output is in
\texttt{finite\_example.txt}. The other programs check translation
determinants, specialization, interpolation and elimination against
four JSON files. The complete run is recorded in \texttt{replay.txt}.
The general proofs do not depend on these finite tests.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the Complex Geometry of Integers research program and specified the integer observation problem.

OpenAI's ChatGPT and Codex assisted with the translation determinants, the residue-field argument and the examples. They also assisted with the literature search, proof checks, verification software and manuscript preparation. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.


\begin{thebibliography}{10}
\raggedright

\bibitem{BGT}
J. P. Bell, D. Ghioca and T. J. Tucker,
The dynamical Mordell--Lang problem for \'etale maps,
\emph{Amer. J. Math.} \textbf{132} (2010), 1655--1675.
\arxiv{0808.3266}.

\bibitem{ESS}
J.-H. Evertse, H. P. Schlickewei and W. M. Schmidt,
Linear equations in variables which lie in a multiplicative group,
\emph{Ann. of Math.} (2) \textbf{155} (2002), 807--836.
\arxiv{math/0409604}.

\bibitem{H74}
R. Hao, CGI 74 --- Recovering points and tangent vectors from
logarithmic sine measurements in \(4d+1\) or \(4d+2\) readings,
\emph{Complex Geometry of Integers}, Paper~74,
Hexagon submission 2701.00453v1.

\bibitem{Pila}
J. Pila,
\href{https://swc-math.github.io/aws/2023/2023PilaNotes.pdf}{Point-counting and applications},
Arizona Winter School lecture notes, 2023.

\bibitem{Scanlon}
T. Scanlon,
A Euclidean Skolem--Mahler--Lech--Chabauty method,
\emph{Math. Res. Lett.} \textbf{18} (2011), 833--842.
\doi{10.4310/MRL.2011.v18.n5.a3}. \arxiv{1010.0482}.

\bibitem{DMM}
L. van den Dries, A. Macintyre and D. Marker,
The elementary theory of restricted analytic fields with exponentiation,
\emph{Ann. of Math.} (2) \textbf{140} (1994), 183--205.
\doi{10.2307/2118545}.

\bibitem{DM}
L. van den Dries and C. Miller,
On the real exponential field with restricted analytic functions,
\emph{Israel J. Math.} \textbf{85} (1994), 19--56.
\doi{10.1007/BF02758635}. Correction, \textbf{92} (1995), 427.
\doi{10.1007/BF02762093}.
\end{thebibliography}
\end{document}